\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,63,89}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Chaotic multiplications on every separable infinite-dimensional Banach space and common operators on function spaces},
 pdfauthor={},pdfsubject={Functional analysis}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\I}{\mathcal I}
\newcommand{\R}{\mathcal R}
\newcommand{\A}{\mathcal A}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Real}{Re}
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{ink} Chaotic multiplications on every separable\\[3pt]
infinite-dimensional Banach space and\\[3pt]
common operators on function spaces\par}
\end{center}
\begin{abstract}
Every separable infinite-dimensional complex Banach space admits a
commutative associative product of norm at most one and an element $a$
such that both $\{c a^k:c>0,\ k\ge1\}$ and
$\{a(1+a)^n:n\ge1\}$ are dense. The product can be nuclear. Consequently
$I+L_a$ is hypercyclic with spectrum $\{1\}$, yet its direct sum with
itself has no cyclic vector. These conclusions answer Questions 6.1,
6.3 and 6.4 in the arXiv version of Shkarin's \emph{Chaotic Banach
algebras}. A second construction gives a common quasinilpotent
contraction on all order-continuous rearrangement-invariant
K\"othe--Bochner spaces over the unit interval with a fixed nonzero
separable fibre. Every nonzero vector is cyclic. We give a positive
version for two classes of lattice fibres and, separately, a version
where scaled powers approximate every polynomial without constant term
and every nonconstant analytic germ recovers the generator in norm.
\end{abstract}


\section{Two problems about powers}
Write $\F=\mathbb R$ or $\mathbb C$. A cyclic vector for a bounded
operator has dense linear span of its orbit. For a hypercyclic vector
the orbit itself is dense. A supercyclic vector has dense scalar
multiples of its orbit. We consider two ways in which very small powers
can have considerable freedom after rescaling.

\subsection{Multiplication on a prescribed Banach space}
Following Shkarin \cite[Definition~1.1]{Sh}, a complex Banach algebra
is \emph{chaotic} if some $a$ is both a supercyclic element and an
almost hypercyclic element. This means that
\[
 \{c a^k:c\in\mathbb C,\ k\ge1\}
 \quad\text{and}\quad
 \{a(1+a)^n:n\ge1\}
\]
are dense in the algebra. The symbol $1$ denotes the identity of the
unitization. This terminology concerns two orbit conditions on the
same element. No density of periodic points is intended.

Shkarin constructed a chaotic Banach algebra and asked which separable
infinite-dimensional Banach spaces admit such multiplications, singling
out Hilbert space. The questions on the product, the singleton spectrum
and noncyclic direct squares are numbered 6.1, 6.3 and 6.4 in
\cite{Sh}, and 5.1, 5.3 and 5.4 in the author's shorter version
\cite{ShShort}. The last question is attributed there to Bayart and
Matheron \cite{BM}. We use the arXiv numbering throughout.

\begin{theorem}\label{chaos}
Let $B$ be a separable infinite-dimensional Banach space over $\F$.
Let $\mathcal S$ be a countable nonempty family of infinite subsets of
$\mathbb N$ and let $\Gamma$ be a countable subset of the unit circle
in $\F$ containing $1$. There exist a commutative associative bilinear
product $\mu$ on $B$ of norm at most one and an element $a\in B$ such
that for each $S\in\mathcal S$ and $\zeta\in\Gamma$ the two sets
\[
 \{c a^k:c>0,\ k\in S\},\qquad
 \{a(\zeta+a)^n:n\in S\}
\]
are dense in $B$. Each remains dense on deleting any finite set of times.
The algebra is radical, with a dense increasing union of finite-dimensional
nilpotent subalgebras. Moreover the product admits a representation
\begin{equation}\label{nuclear}
 \mu(u,v)=\sum_j f_j(u)g_j(v)b_j,\qquad
 \sum_j\norm{f_j}\norm{g_j}\norm{b_j}<\infty,
\end{equation}
where $f_j,g_j\in B^*$ and $b_j\in B$. The sum of norms in
\eqref{nuclear} can be made arbitrarily small.
\end{theorem}

In particular the original norm of $B$ is submultiplicative. Taking
$B=\ell^2$ answers the Hilbert space instance of Question 6.1.
The countability restriction on $\Gamma$ is important. This statement
does not answer Question 6.2, which asks for every unimodular scalar
simultaneously.

\begin{corollary}\label{direct}
On every separable infinite-dimensional complex Banach space there is
a hypercyclic operator $U=I+L$ with $\sigma(U)=\{1\}$, $L$ nuclear and
quasinilpotent, and $U\oplus U$ noncyclic. In particular this gives
affirmative answers to Questions 6.3 and 6.4.
\end{corollary}
We use the multiplication argument of \cite[Proposition~1.4]{Sh} with $L=L_a$. We prove this and a quantitative
strengthening in Section~\ref{sec:consequences}.

\subsection{A common operator on many function spaces}

Write $\Omega=[0,1)$ with Lebesgue measure and $\F=\mathbb R$ or $\mathbb C$.
For a rearrangement-invariant Banach function space $X$ on $\Omega$ and a
Banach space $E$ over $\F$, let $X(E)$ consist of the strongly measurable
functions modulo equality almost everywhere for which
\[
 \norm{f}_{X(E)}=\big\Vert\,\norm{f(\cdot)}_E\,\big\Vert_X<\infty.
\]
We use the usual Banach function space convention \cite{BS}. In particular
$1\in X$, $X$ embeds continuously in $L^1$, and $X$ is solid. Its norm is
order continuous if $0\le h_j\downarrow0$ almost everywhere with $h_1\in X$
implies $\norm{h_j}_X\to0$. Denote the class of such rearrangement-invariant
spaces by $\mathcal X$.

\begin{theorem}\label{thm}
Let $E\ne0$ be separable. There is a bounded operator $T$ on $L^1(\Omega;E)$
leaving every $X(E)$, $X\in\mathcal X$, invariant. On each of these spaces,
\[
 \norm T\le1,\qquad \lim_{j\to\infty}\norm{T^j}^{1/j}=0,\qquad
 \overline{\{q(T)f:q\in\F[z]\}}=X(E)\quad(f\ne0).
\]
If $E$ is a Banach lattice with order-continuous norm, or $E=C(K)$ with
the usual order for a compact metrizable space $K$, the same conclusions
hold with $T$ positive.
\end{theorem}

The cyclicity statement excludes all nonzero proper closed invariant
linear subspaces, including those which are not lattice ideals. Conversely,
the closure of a polynomial orbit is a closed invariant subspace. The
separability hypothesis is necessary even for one $X$, since a cyclic
space is separable and constant functions give a copy of $E$.

The Hilbert space construction of Anthropic \cite{Anthropic} and the
positive companion matrix of Tradacete \cite{Tradacete} provide the
finite-dimensional starting point. Tradacete's Theorem~1.1 already
refuted the general positive-operator conjecture of Abramovich and
Aliprantis \cite[Sec.~10.3]{AA} on scalar $L^2[0,1]$. Mathur and
Gupta \cite{MG} treated reflexive scalar $L^p$ spaces. Our question
concerns a common restriction of one operator for arbitrary separable
fibres, including fibres without a Schauder basis. The positive conclusion
for $L^p(\Omega;\ell^q)$, $1\le p,q<\infty$, concerns the atomless
function lattice. On the atomic lattice $\ell^2$, Kmita and Lizama
\cite{KL} obtain a positive example with spectrum $[0,1]$.

For mere existence on $L^1(\Omega;E)$ there is an earlier route.
This space contains a complemented copy of $\ell^1$ obtained by taking
a norm-one projection onto one line of $E$ and averaging over a countable
partition into positive-measure cells. Apply Grivaux and Roginskaya
\cite[Theorem~1.1]{GR} with $Z=\ell^1$ and the $\ell^1$-sum. Their
operator has every nonzero orbit dense, which is impossible for a
quasinilpotent operator since its powers tend to zero in norm. Here it
is the linear span of each such orbit that is dense.

\begin{corollary}
Every nonzero separable Banach space embeds isometrically as a contractively
complemented subspace of a Banach space carrying a quasinilpotent contraction
with no nonzero proper closed invariant subspace. The ambient space can
be taken reflexive whenever the given space is reflexive, and without
the approximation property whenever the given space lacks it.
\end{corollary}
\begin{proof}
Use constants in $L^2(\Omega;E)$ and the projection given by integration.
For reflexive $E$, reflexivity follows from the Bochner space theorem
of Phillips \cite[IV.1, Corollary~2]{DU}.
Finite-rank approximation of the identity uniformly on compact sets in
the ambient space would pass to $E$ by inclusion and projection.
\end{proof}

\begin{theorem}\label{analytic}
Let $E$ be as in Theorem~\ref{thm}, with no order assumption, and let
$\mathcal S$ be any countable nonempty family of infinite sets of positive
integers. There is a common contraction $T$ satisfying all conclusions
of Theorem~\ref{thm} other than the positivity assertion, with the
following additional properties. Write $\mathcal B_0(T)$ for the norm
closure of the polynomials in $T$ with zero constant term.
\begin{enumerate}
\item For each $S\in\mathcal S$ and each $X\in\mathcal X$,
\[
 \overline{\{cT^m:c>0,\ m\in S\}}^{\,\|\cdot\|}
   =\mathcal B_0(T)\quad\text{in }\mathcal L(X(E)).
\]
For a specified polynomial without constant term the approximants can
be chosen to converge uniformly over all $X\in\mathcal X$.
Every nonzero vector is supercyclic even using only positive scalar
multiples and times from $S$.
\item For every nonconstant analytic germ $f$ at zero,
\[
 \mathcal B_0(f(T)-f(0)I)=\mathcal B_0(T).
\]
Here the coefficients belong to the scalar field. In particular all
these $f(T)$ have the same commutant and the same two closed invariant
subspaces as $T$. For fixed $f$ a common sequence of polynomials in
$f(T)$ recovers $T$ in norm uniformly over $X\in\mathcal X$.
\end{enumerate}
\end{theorem}

The versions must be distinguished. Positive scalar multiples of powers
of a positive operator cannot send a nonzero positive vector densely
through a nonzero Banach lattice, since its positive cone is closed and
proper. Theorem~\ref{analytic} concerns a different choice of operator.

The analytic assertion has significant precedents. Gallardo-Guti\'errez
and Read \cite{GGR} obtained the transitivity of all nonconstant analytic
germs on $\ell^1$. Kmita and Lizama \cite[Theorem B]{KLB} obtained
norm-closed algebra recovery on Hilbert space, with numerical range and
resolvent properties that we do not claim. They also used cancellations
among multipliers and weak limits of powers in \cite{KLcomm}.
Here we obtain a norm approximation of arbitrary polynomial targets
along prescribed sets of times together with simultaneous control
over the base norms. The finite identity behind it is proved in
Section~\ref{sec:cycle}.

One obstacle is that the finite-dimensional projections used to describe
$E$ can have unbounded norms. Section~\ref{sec:coordinates} constructs
compatible coordinates. Section~\ref{sec:representation} bounds variable
matrices in their original coordinates, independently of later subdivisions.
Sections~\ref{sec:step} and~\ref{sec:limit} turn those matrices into
polynomials. The cyclicity argument works directly with scalar densities of a
functional against fixed vectors in $E$. It never approximates a general
vector by applying the finite-dimensional projections to it.

\section{An extension of a truncated polynomial algebra}\label{sec:ext}

The key point is that the product can change very little while the
generator acquires a prescribed high-power value. We keep every product
of old vectors exactly. The estimates have to hold in fixed Banach
space coordinates, since even very poor coordinate projections must
be allowed.

For $d\ge2$ write
\[
 A_d=t\F[t]/(t^d)=\operatorname{span}\{t,\ldots,t^{d-1}\},
\]
the augmentation ideal of the truncated polynomial ring. All the
algebras in this section are finite dimensional. By coordinates on an
extension of $A_d$ we mean that a fixed old basis is followed by
additional prescribed basis vectors. Transporting a multiplication to
these coordinates amounts to specifying which algebra elements these
vectors represent.

\begin{lemma}[Two prescribed approximations]\label{extension}
Fix an old basis of $A_d$, a target $p(t)\in A_d$ and an infinite set
$S\subset\mathbb N$. In either of the following two cases there is
an integer $m$ and a family of products on a fixed space of dimension
$md-1$, containing $A_d$ as the first $d-1$ coordinates.
Each product is isomorphic to $A_{md}$ and restricts exactly to the
old product. In the fixed coordinates every product involving a new
basis vector tends to zero. There are generators $x\to t$ with the
following additional property, as the parameter $N$ tends to infinity.
\begin{enumerate}
\item For any fixed $k\in S$ sufficiently large in terms of $d$, one can
arrange $N^{k-1}x^k\to p(t)$.
\item For fixed $|\zeta|=1$ in $\F$, one can arrange
$x(\zeta+x)^N\to p(t)$ along a sequence $N\to\infty$ in $S$.
\end{enumerate}
The integer $m$ is fixed before taking the limit and may be required
to exceed any given bound.
\end{lemma}

\begin{proof}
We give the algebraic model, verify independence of the required
coordinates, and estimate all products in the resulting basis.

\smallskip\noindent\emph{The extension and the two errors.}
In the unital algebra $R=\F[y]/(y^{md})$ put $z=y^m$ and
$R_0=\F[z]/(z^d)\subset R$. This inclusion is faithful. Every element
of $R$ has a unique expansion in $1,y,\ldots,y^{m-1}$ over $R_0$,
by sorting powers modulo $m$. For each positive integer $N$ identify
the old algebra with the ideal of $R_0$ spanned by
\[
 t^i=N^{-i}z^i,\qquad 1\le i<d .
\]
The old basis is fixed abstractly. Its images in $R$ depend on $N$.
We work in the augmentation ideal $yR$ and take $x=y/N$, a generator
because every nonconstant monomial is a multiple of a power of $x$.
Define
\[
 v=y-z,\qquad
 w=G_N(y)-P_N(z),\qquad P_N(z)=N p(z/N),
\]
where $p$ is the representative of degree below $d$ with zero constant
term. Use the polynomials
\[
 G_N(y)=y^k \quad\text{in case 1},\qquad
 G_N(y)= y(\zeta+y/N)^N \quad\text{in case 2}.
\]
Thus $x-t=v/N$ and the difference from the desired target is precisely
$w/N$ in either case. The coordinates to be chosen must make both
$v/N$ and $w/N$ small without making any new product large.

\smallskip\noindent\emph{Independence in a fixed finite jet.}
Put $D=2d+2$. In case 1 take $k>D$ in $S$. In case 2 pass to a sequence
$N\in S$ tending to infinity with $\zeta^N\to\omega$, $|\omega|=1$.
Coefficient by coefficient the functions $G_N$ tend to
\[
 G(y)=y^k\quad\text{or}\quad G(y)=\omega y\exp(y/\zeta),
\]
respectively. For the second limit the coefficient of $y^{j+1}$ is
$\zeta^{N-j}\binom Nj N^{-j}$, which tends to $\omega\zeta^{-j}/j!$.
The series
\begin{equation}\label{indep}
 y^i G(y)^j,\qquad i,j\ge0,\quad i+j\le D
\end{equation}
are linearly independent. In case 1 the integers $i+kj$ are all
different because $0\le i\le D<k$. In case 2 a relation would have
the form $\sum_{j=0}^D Q_j(y)\exp(jy/\zeta)=0$ with each $Q_j$ a
polynomial. The series converge everywhere. Set $y=\zeta s$ for real
$s$ and divide by the exponential of the largest index with a nonzero
polynomial. As $s\to+\infty$ that polynomial would tend to zero, which
is impossible. For each $j$ the powers $y^{i+j}$ are distinct, proving
the independence asserted.

A finite family of independent formal series remains independent
modulo $y^m$ for sufficiently large $m$. Indeed, the kernels of the
successive coefficient maps from the finite-dimensional space of
relations are nested with zero intersection, so they eventually vanish.
Choose such an $m$, increasing it as needed. This is the only choice
of extension dimension. In particular $m$ does not grow with $N$.

\smallskip\noindent\emph{A basis with bounded structure coefficients
before scaling.}
Reduce modulo $zR$ to get $\F[y]/(y^m)$. The elements
\[
 1,\qquad v^i w^j\quad(1\le i+j\le D)
\]
reduce to $1$ and $y^iG_N(y)^j$. By \eqref{indep} their limits are
independent modulo $y^m$. Complete the limiting family to a basis by
some monomials $y^\ell$, $1\le\ell<m$. Use precisely these same
monomials for every large $N$. Denote the resulting family in $R$
by $1$ and $b_\nu$, where $\nu$ ranges over the nonconstant monomials
in $v,w$ retained above and the added monomials in $y$. In particular
$v$ and $w$ themselves occur.

This family is an $R_0$-basis of $R$. For example, let $C$ be the
matrix of its columns in the original $R_0$-basis and $C_0$ its reduction
modulo $z$. The latter tends to an invertible scalar matrix, and
$C=C_0(I+H)$ with entries of $H$ in $zR_0$. Hence
\[
 C^{-1}=\left(\sum_{q=0}^{d-1}(-H)^q\right)C_0^{-1}.
\]
The coefficients of $C$ are bounded in $N$: $P_N$ has coefficients
$p_iN^{1-i}$, and only finitely many convergent coefficients of $G_N$
are needed. The displayed formula proves boundedness of the inverse
coefficients as well. Consequently products in the scalar basis
\[
 z^s,\quad z^s b_\nu\qquad (0\le s<d)
\]
have bounded structure coefficients, with bounds allowed to depend on
$d,m,k,p,\zeta$. Apart from $1$, all these vectors have zero constant
coefficient, so deleting $1$ gives a basis of $yR$. In particular no
product of two vectors in $yR$ produces a scalar component.

\smallskip\noindent\emph{Scaling the new coordinates.}
Give $b_\nu=v^i w^j$ degree $h_\nu=i+j$, and give the added monomials
degree $D$. With $\alpha(h)=h/2+1/4$ assign the new coordinate vectors
to
\begin{equation}\label{scaled}
 E_{s,\nu}=N^{-\alpha(h_\nu)} z^s b_\nu,\qquad 0\le s<d .
\end{equation}
The old basis is unchanged in the abstract coordinates, with the old
powers represented by $N^{-i}z^i$. We check the products in these
coordinates.

\begin{enumerate}
\item Two old powers multiply as before, including the zero truncation.
For a mixed product, $t^i E_{s,\nu}=N^{-i} E_{s+i,\nu}$ if $s+i<d$,
and it vanishes otherwise. Each such coefficient tends to zero.
\item For two of the designated monomials of degrees $h,h'$ with
$h+h'\le D$, their product before scaling is exactly the designated
monomial of degree $h+h'$, with the powers of $z$ also added. If it
survives truncation, the coefficient is
\[
 N^{\alpha(h+h')-\alpha(h)-\alpha(h')}=N^{-1/4}.
\]
\item Every other new pair has $h+h'>D$, including every pair
involving an added monomial. Expand the unscaled product by bounded
structure coefficients. Each new-coordinate coefficient is bounded
by a constant times
$N^{\alpha(D)-\alpha(h)-\alpha(h')}$. Each old-coordinate coefficient
is bounded by a constant times
$N^{d-1-\alpha(h)-\alpha(h')}$, because $z^s=N^s t^s$ for $1\le s<d$.
Both exponents are strictly negative since
$\alpha(h)+\alpha(h')\ge(D+1)/2+1/2$.
\end{enumerate}

Changing from the old power basis to the prescribed old basis uses a
fixed invertible matrix, so all these convergence statements persist.
Finally $v$ and $w$ have assigned degree one. In the coordinates
\eqref{scaled}, each of $v/N,w/N$ is $N^{-1/4}$ times one new basis
vector. This proves both approximations and completes the proof.
\end{proof}

\section{Passing to the given Banach space}\label{sec:infinite}

\subsection*{Coordinates and control of the product}
Choose a sequence of pairs $(u_j,\psi_j)\in B\times B^*$ such that
$\psi_j(u_i)=\delta_{ji}$, the vectors have dense span and the
functionals separate points. Here is a construction to emphasize
that bounded partial sum projections are unnecessary. Choose a dense
sequence of vectors and a separating sequence of functionals, for
instance norming functionals at a dense set of unit vectors. Include
their successive members alternately in the two spans. With
$P=\sum u_j\psi_j$ the current finite projection, append a nonzero
$(I-P)b$ with a functional that vanishes on $\ran P$ and takes value one
on the new vector, by Hahn--Banach. For a nonzero $\psi(I-P)$
append this functional and a vector in $\ker P$ on which it takes
value one. Skip zero residuals. Infinite dimensionality ensures that
the construction does not stop.

Put $B_l=\operatorname{span}\{u_1,\ldots,u_l\}$. A prescribed product
on $B_l$ extends to a finite-rank bilinear map on $B$ by
\[
 \mu_l(b,c)=\sum_{i,j\le l}\psi_i(b)\psi_j(c)(u_i u_j).
\]
It is associative whenever the original product is associative, by
biorthogonality. It agrees exactly with the prescribed product on $B_l$.
If the next product extends the old one exactly, the difference
between the two extended maps is given by the same sum over pairs
with at least one new index. Thus its bilinear norm and the cost of
a representation of the form \eqref{nuclear} are bounded by
\begin{equation}\label{cost}
 \sum_{\substack{i,j\le l'\\\max(i,j)>l}}
       \norm{\psi_i}\norm{\psi_j}\norm{u_i u_j}.
\end{equation}
Here $l'=md-1$ is fixed before $N$ is chosen in Lemma~\ref{extension}.
Assign the new coordinates to $u_{l+1},\dots,u_{l'}$ in any fixed order.
All norms of the finitely many vectors and functionals involved are
fixed. The lemma makes \eqref{cost} arbitrarily small even when these
norms are large.

\subsection*{Scheduling dense values}
Choose a countable dense set $D_0$ of finite linear combinations of
the $u_j$. Use a sequence of requests, repeating each infinitely
often. A request consists of a target $b\in D_0$, a set $S\in\mathcal S$,
and either a scaled power or one of the parameters $\zeta\in\Gamma$.
Take the requests in an order in which the requested target belongs
to the current finite-dimensional space. For example, cycle through
longer and longer initial lists, postponing temporarily unavailable
requests and inserting a request with target zero whenever needed.
Each extension increases the dimension, so every target becomes
available. All times may be required to exceed all previously chosen
times.

Start with $B_1$ carrying the zero product, identified with $A_2$
by $u_1=t$. At stage $j\ge1$ let $t$ denote the current generator
$a_{j-1}$, starting with $a_0=u_1$. The current finite algebra is
$A_d$ with this generator, so the target is $p(t)$ for a polynomial
without constant term. Apply Lemma~\ref{extension}. Write $a_j=x$.
The recorded expression at the new stage is a polynomial
\[
 F_j(z)=N^{k-1}z^k\quad\text{or}\quad F_j(z)=z(\zeta+z)^N .
\]
Its exponent is an allowed time. Choose $N$ large enough that
$\norm{F_j(a_j)-b}<2^{-j}$, the change in generator is as small
as specified below, and \eqref{cost} satisfies the prescribed budget.
There is no dependence on future choices in these conditions.

\subsection*{Preserving all previous values}
Fix $0<\xi\le1$. Require the sum in \eqref{cost} at stage $j$ to be
at most $\xi 2^{-j}$. Thus every partial product has bilinear norm at
most one and the limiting sum has \eqref{nuclear} with cost at most
$\xi$. For the generators put $R=\norm{u_1}+1$. After recording
$F_i(z)=\sum_k c_{ik}z^k$ choose $0<\rho_i\le1$ such that
\[
 \rho_i\sum_{k\ge1} k|c_{ik}| R^{k-1}\le2^{-i}.
\]
Start with $\rho_0=1$ and require
$\norm{a_j-a_{j-1}}<2^{-j}\min_{0\le i<j}\rho_i$.
This is possible because only earlier polynomials are involved.
The generators converge to $a$ in the ball of radius $R$ with
$\norm{a-a_i}\le\rho_i$.

The limiting product is bounded, commutative and associative, since
these identities hold on the dense union and products of old vectors
are unchanged. In particular $F_i(a_i)$ in the limit algebra is exactly
the vector recorded at stage $i$. By telescoping the powers of $a$ and
$a_i$ with this fixed product we get
\[
 \norm{F_i(a)-b_i}\le\norm{F_i(a)-F_i(a_i)}
                        +\norm{F_i(a_i)-b_i}\le2^{1-i}.
\]
Every request recurs arbitrarily late, giving both density assertions.
This argument allows the coefficients $N^{k-1}$ and the derivatives
of the recorded polynomials to grow without bound.

Every element is quasinilpotent. Indeed, given $b\in B$ and
$\epsilon>0$, choose an old nilpotent vector $c$ within $\epsilon$
of $b$, with $c^q=0$. Expand $b^n=(c+(b-c))^n$. Only the terms with
powers $c^j$, $0\le j<q$, survive, so
$\limsup_n\norm{b^n}^{1/n}\le\epsilon$.
In a commutative algebra this gives radicality, since the geometric
series for $1-bu$ converges in the unitization for every $u$ in the
unitization. This completes the proof of Theorem~\ref{chaos}.

\section{Multiplication operators and noncyclic squares}\label{sec:consequences}

\begin{proof}[Proof of Corollary~\ref{direct}]
Let $L=L_a$ be multiplication by $a$ from Theorem~\ref{chaos}.
The representation \eqref{nuclear} makes $L$ nuclear, and
$\norm{L^j}\le\norm{a^j}$ gives $\sigma(L)=\{0\}$.
Set $U=I+L$. Its orbit of $a$ contains the dense set $a(1+a)^n$,
and its spectrum is $\{1\}$.

For any pair $(u,v)$ consider the bounded map
$C_{u,v}(b,c)=vb-uc$ into $B$. By commutativity and associativity it
annihilates $(U^n u,U^n v)$ for every $n\ge0$.
If it is nonzero, its proper closed kernel prevents cyclicity.
If it is zero, both $u$ and $v$ annihilate $B$, so the pair is fixed
and again cannot be cyclic. This proves the result.
\end{proof}

The same proof applies to every $\zeta I+L$ for $\zeta\in\Gamma$
with the same hypercyclic vector $a$. Every power of such an operator
is hypercyclic if one includes the arithmetic progressions of multiples
in $\mathcal S$. Every direct square is noncyclic, since its orbits
are subsequences of direct-square orbits in the proof. The operator
$L$ itself is supercyclic with positive scalars, because
$L^{k-1}a=a^k$. It has a noncyclic direct square by exactly the same
bilinear kernel, with the pair in the exceptional case sent to zero.

\begin{proposition}\label{rate}
Given any positive nonincreasing sequence $(\epsilon_j)_{j\ge1}$,
one can require in Corollary~\ref{direct} that the approximation numbers
\[
 a_j(L)=\inf_{\operatorname{rank} F<j}\norm{L-F}
\]
satisfy $a_j(L)\le\epsilon_j$ for every $j$. The same bound holds
for multiplication by every vector of norm at most $R$.
\end{proposition}
\begin{proof}
Let $l_i$ be the dimension after step $i$, with $l_0=1$. Once the
dimension $l_i$ is chosen and before selecting $N$, make the cost at
step $i$ at most $2^{-i}\epsilon_{l_i}/R$, in addition to the previous
requirements. Since the initial multiplication vanishes, the
approximation by zero works for $1\le j\le l_1$. For
$l_{i-1}<j\le l_i$ the partial multiplication through step $i-1$ has
rank at most $l_{i-1}$ after fixing one argument. Its tail costs at most
$\sum_{h\ge i}2^{-h}\epsilon_{l_h}\le\epsilon_{l_i}\le\epsilon_j$.
\end{proof}

On Hilbert space the approximation numbers are the singular values.
For example, prescribing $\epsilon_j=2^{-j^2}$ gives a perturbation
belonging to every Schatten class of positive exponent. On an arbitrary
Banach space the construction uses neither an approximation property
nor a Schauder basis. The small finite-rank approximations are built
into this particular multiplication.

\paragraph{Where the two constructions differ.}
In Theorem~\ref{chaos} each finite stage is an exact subalgebra.
A nonzero proper closed ideal is invariant under every multiplication
operator, so supercyclicity of a particular element gives no conclusion
of cyclicity at every nonzero vector. The function-space construction
below uses approximate inclusions of polynomial actions and two
independent scalar tests instead. Its quasinilpotent generator cannot
be hypercyclic. The additional freedom in its scaled powers will act
on every nonzero vector.

\section{Compatible finite coordinates}\label{sec:coordinates}

\begin{lemma}\label{coord}
There are finite systems $(e_i^n,\phi_i^n)_{1\le i\le r_n}$ in $E\times E^*$,
$n\ge0$, with $r_n\ge1$ and $\phi_i^n(e_j^n)=\delta_{ij}$. The spans on
each side increase. The union of the vector spans is dense and the
functionals separate points. In the expansions
\[
 e_i^n=\sum_a U_{ai} e_a^{n+1},\qquad
 \phi_i^n=\sum_a V_{ia}\phi_a^{n+1}
\]
the transition matrices $U,V$ are entrywise nonnegative and $VU=I$.
In the positive cases of Theorem~\ref{thm}, the vectors and functionals
can all be taken positive.
\end{lemma}
\begin{proof}
\emph{General spaces.}
Use successive initial segments of the biorthogonal sequence constructed in Section~\ref{sec:infinite}. In finite dimension use a basis and its dual at every step. The transitions include and restrict coordinates.

\emph{Order-continuous lattices.}
A summable linear combination with strictly positive coefficients of a
dense sequence of positive unit vectors is a weak unit. Indeed, a positive
vector disjoint from the sum is disjoint from each term, hence by
continuity from itself. The representation theorem for order-continuous
lattices with weak unit \cite[Theorem~1.b.14]{LT} realizes $E$ as a
function ideal on a probability space with $1\in E\hookrightarrow L^1$.
In the complex case use the lattice complexification of the real
representation. Truncation and uniform step approximation give density
of simple functions. Choose countably many such functions dense in $E$
and refine their partitions successively, removing null cells.
Take indicators of the current cells and normalized cell integrals.
Refinement adds indicators and forms convex combinations of averages.
The increasing finite algebras generate the measure algebra modulo null
sets, since every indicator is approximated in $L^1$ by their simple
functions. A function whose integrals vanish on all the cells therefore
vanishes almost everywhere by uniqueness of finite measures.

\emph{Continuous functions.}
Fix a compatible metric on $K$. Choose nested finite sets $D_n$ whose
open $\eps_n$-balls cover $K$, with $\eps_n\downarrow0$.
Let $R_n$ restrict to $D_n$. A continuous partition of unity subordinate
to these balls with all other nodes removed defines a positive unital
map $J_n:\ell^\infty(D_n)\to C(K)$ satisfying $R_nJ_n=I$.
Then $P_n=J_nR_n$ is contractive and $\norm{P_n h-h}_\infty$ is at most
the modulus of continuity of $h$ at $\eps_n$. Choose the successive radii
small enough that
\[
 \norm{(P_{n+1}-I)|_{\ran J_n}}\le 2^{-n-1}.
\]
This is possible by compactness of the unit ball in $\ran J_n$.
The operators $P_m\cdots P_{n+1}J_n$ converge in norm as $m\to\infty$
to a positive operator $B_n$ with $\norm{B_n-J_n}\le2^{-n}$, since the
step from $m$ to $m+1$ costs at most $2^{-m-1}$. Every later interpolation
fixes values on $D_n$, so $R_nB_n=I$. Passing to the limit gives
$B_n=B_{n+1}R_{n+1}J_n$. Use the columns of $B_n$ and the evaluations on
$D_n$. The displayed factorization gives the positive vector transitions,
and nested nodes give the dual transitions. The union of the nodes is
dense and $B_n R_n h\to h$ uniformly.

In every case biorthogonality gives $VU=I$.
\end{proof}

\begin{lemma}\label{order}
Let $\mathcal U,\mathcal V$ be block diagonal repetitions of $U,V$ with
matching blocks. If $t$ is strictly lower triangular in a given order,
$b=\mathcal U t\mathcal V$ is strictly lower triangular in some order.
The map $t\mapsto b$ is multiplicative and preserves entrywise
nonnegativity.
\end{lemma}
\begin{proof}
Since $\mathcal V\mathcal U=I$ and both matrices are nonnegative, a fine
coordinate whose row of $\mathcal U$ and column of $\mathcal V$ are both
nonzero can meet only the same single old index on both sides. Otherwise
there would be a positive off-diagonal entry in the product. Put zero
rows of $\mathcal U$ first, coordinates meeting both sides next in order
of their old indices, and all remaining coordinates last. The latter
have zero columns of $\mathcal V$. In the middle group a nonzero entry
of $b$ must strictly raise the old index. This proves triangularity.
The other assertions follow by multiplication.
\end{proof}

\section{A bound for variable matrices}\label{sec:representation}

Let $\I_n$ partition $[0,1-2^{-n-1})$ into finitely many half-open intervals
of positive length, initially just one. Each step bisects every old
interval and partitions the fresh gap into finitely many new intervals.
Write $I(s)=\inf I+|I|s$ for $0\le s<1$. At level $n$ the coordinates
are pairs $Ii=(I,i)$ with $I\in\I_n$ and $1\le i\le r_n$. Denote their
number by $d_n$. A bounded measurable matrix function $A(s)$ on these
coordinates defines an operator supported on the covered interval by
\begin{equation}\label{defR}
 (\R_n(A) f)(I(s))
 =\sum_{i,J,j} e_i^n A_{Ii,Jj}(s)\phi_j^n(f(J(s))).
\end{equation}
Set the output to zero elsewhere. Biorthogonality gives
$\R_n(A)\R_n(B)=\R_n(AB)$ for pointwise products. The representation
need not be unital, so $q(\R_n(A))=\R_n(q(A))$ will be used only when
$q(0)=0$. In the positive cases a nonnegative matrix function gives a
positive operator.

\begin{lemma}\label{norm}
There is a finite $C_n\ge1$, independent of $X\in\mathcal X$, such that
\begin{equation}\label{bound}
 \norm{\R_n(A)}_{X(E)\to X(E)}
 \le C_n\operatorname*{ess\,sup}_{s\in\Omega}
             |A(s)|_{\max},\qquad
 |A|_{\max}=\max_{Ii,Jj}|A_{Ii,Jj}|.
\end{equation}
\end{lemma}
\begin{proof}
Copy a scalar function $h$ on $J$ to $I$ by sending $h(J(s))$ to
the point $I(s)$, extending by zero. Put $k=\lceil |I|/|J|\rceil$.
Partition $I$ into $k$ equal intervals and on \emph{each} put a fresh
affine copy of the whole function on $J$. For every threshold $\tau\ge0$
the measure above $\tau$ in absolute value on each copy is
\[
 \frac{|I|}{k|J|}\,\big|\{x\in J:|h(x)|>\tau\}\big|.
\]
This is at most the original measure on $J$. Thus each copy has norm
at most $\norm{h\ind_J}_X$, by domination of decreasing rearrangements.
Their disjoint sum is equimeasurable with the initial copy on $I$.
Its norm is consequently at most $k\norm{h\ind_J}_X$.

Apply the estimate to $\phi_j^n(f)$ on $J$ and use solidity to bound
the coefficient multiplier. The triangle inequality gives \eqref{bound}
with
\[
 C_n=1+\sum_{Ii,Jj}\left\lceil\frac{|I|}{|J|}\right\rceil
                       \norm{e_i^n}\norm{\phi_j^n}.
\]
\end{proof}

For old matrices $A_-,A_+$ write $D(A_-,A_+)$ for the matrix on the
next level acting by their respective refinements
$\mathcal U A_\pm\mathcal V$ on the two families of halves and by zero
on the fresh intervals. Here the transition blocks repeat once per old
interval. For variable matrices with
$A_-(s)=A(s/2)$ and $A_+(s)=A((1+s)/2)$ we have
\begin{equation}\label{refinement}
 \R_{n+1}\big(D(A_-,A_+)\big)=\R_n(A).
\end{equation}
Indeed, inserting the two expansions in Lemma~\ref{coord} into
\eqref{defR} replaces $A$ by $\mathcal U A\mathcal V$. The left
and right affine parameters are exactly $s/2$ and $(1+s)/2$.
In particular $D(t,t)$ represents the old constant operator.

\section{Separating the two halves}\label{sec:step}

Call a real matrix \emph{admissible} in a specified order if it is
entrywise nonnegative, strictly lower triangular and positive on its
first subdiagonal. This includes the zero matrix of size one.
If $t$ is admissible of size $d$, then $I,t,\ldots,t^{d-1}$ are linearly
independent by their successive first nonzero subdiagonals. Thus every
$A\in t^2\F[t]$ has a unique polynomial representative
$q_A(z)=z^2p_A(z)$ of degree less than $d$, with the zero representative
when $A=0$. Its coefficients depend continuously and linearly on $A$.

\begin{lemma}\label{step}
Suppose $t$ is admissible at level $n$ and $\K\subset t^2\F[t]$ is compact.
There is a next interval partition and coordinate order, with a spacer
between all the left and all the right coordinates, for which the following
holds. For any $\alpha,\beta>0$ there is an admissible $S$ at level
$n+1$ and a continuous map $G:\K\times\K\to S^2\F[S]$ satisfying
\[
 |S-D(t,t)|_{\max}<\alpha,\qquad
 |G(A_-,A_+)-D(A_-,A_+)|_{\max}<\beta
 \quad (A_\pm\in\K).
\]
\end{lemma}
\begin{proof}
Set $b=\mathcal U t\mathcal V$ in the order from Lemma~\ref{order}.
Let $m$ be the larger of two and the size of $b$, so $b^m=0$.
The next system consists of the left family, one spacer interval,
the right family and $m-1$ further copies of the right family.
The spacer and the additional copies partition the fresh gap into equal
intervals, one for the spacer and one for each copied interval.
Each interval carries all $r_{n+1}$ fibre coordinates. The size and
layout are now fixed, independently of $\alpha,\beta$.

On the right family and its copies use the companion matrix of
\cite[Lemma~2.1]{Tradacete}, for a parameter $\lambda>0$,
\[
 B(v_0,\ldots,v_{m-1})
 =(bv_0+\lambda bv_{m-1},\lambda v_0,\ldots,\lambda v_{m-2}).
\]
Put $H=b\oplus0\oplus B$ and $Z=\diag(b,\ldots,b)$ on the last $m$
blocks. For clarity, the characteristic polynomial of the $m$ by $m$
matrix over the commutative ring $\F[b]$ is
$z^{m-1}(z-b)-\lambda^m b$ by expansion along the first row.
Cayley--Hamilton gives
\[
 B^m=Z(B^{m-1}+\lambda^m I).
\]
The factors commute, so $B^{m^2}=0$. Consequently
\[
 h(z)=z^m\lambda^{-m}
       \sum_{j=0}^{m^2-1}(-\lambda^{-m}z^{m-1})^j
\]
satisfies $h(B)=Z$ by the finite geometric series formula.
Also $h(b)=0$, so $h(H)=0\oplus0\oplus Z=:Y$ is independent of $\lambda$.

Within the last $m$ blocks order first by coordinate of $b$ and then
by copy number. The terms involving $b$ raise the first index and the
other terms raise the copy number. Thus $H$ is nonnegative and strictly
lower triangular. Add $\rho>0$ times the forward shift in the entire
order to get $S$. As $\lambda\downarrow0$, $H\to x:=D(t,t)$. For
each fixed $\lambda$ choose $\rho$ so small that $|S-H|_{\max}$ and
$|h(S)-Y|_{\max}$ are both less than $\lambda$. This order of choices
allows arbitrarily large coefficients in $h$. Then
\[
 W_+=Sh(S)\longrightarrow xY=D(0,t^2),\qquad
 W_-=S^2-W_+\longrightarrow D(t^2,0).
\]
Both matrices belong to $S^2\F[S]$. Set
$G(A_-,A_+)=p_{A_-}(S)W_-+p_{A_+}(S)W_+$.
Its limit is $D(A_-,A_+)$ by multiplicativity of refinement applied to
the monomials of degree at least two. Convergence is uniform on
$\K\times\K$ because the coefficients of the $p_A$ range over a compact
set of bounded degree. This gives both required tolerances.
\end{proof}

\section{The limiting operator and its polynomials}\label{sec:limit}

We construct admissible $t_n$ and compact sets
$\K_n\subset t_n^2\F[t_n]$. Write
\[
 T_n=\R_n(t_n),\qquad
 \A_n=\{A\in t_n^2\F[t_n]:|A|_{\max}\le1\}.
\]
Begin with $t_0$ a sufficiently small positive multiple of the forward
shift to have $\norm{T_0}\le1/4$ on every space, by Lemma~\ref{norm}.
Put $\K_0=\A_0$. At each step use Lemma~\ref{step} on $\K_n$ and take
\begin{equation}\label{sets}
 t_{n+1}=S,\qquad \K_{n+1}=\A_{n+1}\cup G(\K_n\times\K_n).
\end{equation}
We keep the whole compact image. Normalizing its elements after each
step could lose the size of the final pairing.

\subsection*{A positive margin at each completed level}
At level $n\ge1$ let $c_n\ge1$ bound the sums of absolute coefficients
expressing each individual earlier vector or functional in its respective
level-$n$ system. These are finitely many expansions. Put
\[
 a_n=(nc_n)^{-1},\qquad
 M_n=\frac{n^2(1+\sum_i(\norm{e_i^n}+\norm{\phi_i^n}))}
                {\min_{I\in\I_n}|I|}.
\]
Write $L_n,H_n$ for the coordinate sets of the left and right halves of
the old intervals. Let $\D_n$ consist of the pairs $v,u\in\F^{d_n}$ with
\[
 |v|_\infty,|u|_\infty\le M_n,\qquad
 \max_{Ii\in L_n}|v_{Ii}|\ge a_n,\qquad
 \max_{Ii\in H_n}|u_{Ii}|\ge a_n .
\]
This compact set is nonempty. Define the bilinear pairing and the margin
\[
 [v,u]_n=\sum_{Ii}|I|v_{Ii}u_{Ii},\qquad
 \delta_n=\min_{(v,u)\in\D_n}\ \max_{A\in\A_n}\Real[Av,u]_n .
\]
We have $\delta_n>0$. Indeed, if $j$ is the first nonzero position of
$v$, then $t_n^kv$ first becomes nonzero at $j+k$ for $k\le d_n-j$.
Thus the vectors with $2\le k\le d_n-j$ span the tail starting at $j+2$.
The spacer puts every right coordinate in this tail. Choose one there
where $u$ is nonzero and map $v$ to the corresponding coordinate vector
times the conjugate of that entry of $u$. Scale the resulting polynomial
matrix by a positive factor to enter $\A_n$. This gives strict positivity
at every pair. The maximum is continuous by compactness of $\A_n$.

\subsection*{Tolerances and convergence}
Set $\delta_0=1$, $b_0=1/4$ and
$\eta_{n+1}=2^{-n-6}\min_{0\le i\le n}\delta_i$.
Given the data through level $n$, choose $0<b_{n+1}\le b_n/2$ so small
that
\[
 2d_n b_{n+1}\le 2^{-(n+1)d_n},\qquad
 2b_{n+1}\max_{A\in\K_n}\sum_{k\ge1} k\,|[z^k]q_A|\le\eta_{n+1},
\]
where $[z^k]$ extracts the coefficient of degree $k$.
Use the partition from Lemma~\ref{step} to fix $C_{n+1}$ before choosing
$S,G$. Use tolerances $\alpha=b_{n+1}/C_{n+1}$ and
$\beta=\eta_{n+1}/C_{n+1}$ there and complete \eqref{sets}.
Equations \eqref{bound} and \eqref{refinement} imply
$\norm{T_{n+1}-T_n}\le b_{n+1}$ on every $X(E)$.

The operators converge in norm to contractions on all these spaces,
positive in the stated cases. Since $X(E)\hookrightarrow L^1(\Omega;E)$
continuously, the limits are restrictions of the same $T$.
We have $\norm{T-T_n}\le2b_{n+1}$ and $T_n^{d_n}=0$. By telescoping powers
of contractions,
\[
 \norm{T^{d_n}}\le 2d_n b_{n+1}\le2^{-(n+1)d_n}.
\]
Submultiplicativity gives quasinilpotence. The same telescoping inequality
and $q_A(0)=0$ give
\begin{equation}\label{poly}
 \norm{q_A(T)-\R_n(A)}\le\eta_{n+1}\qquad(A\in\K_n).
\end{equation}

\begin{proposition}\label{lift}
Let $A(s)$ take values in $\A_n$ and be constant on the dyadic intervals
of length $2^{-k}$. There is a single $q\in\F[z]$ satisfying, on every
$X(E)$,
\[
 \norm{q(T)-\R_n(A)}\le\sum_{j>n}\eta_j\le\delta_n/32.
\]
\end{proposition}
\begin{proof}
If $k>0$, set $A_\pm$ as in \eqref{refinement}. Replace
$D(A_-(s),A_+(s))$ by $G(A_-(s),A_+(s))$ at level $n+1$.
Equation \eqref{refinement} is exact and \eqref{bound} charges at most
$\eta_{n+1}$ for the replacement, independently of the number of values.
The new function has values in $\K_{n+1}$ and dyadic depth $k-1$.
Repeat, using \eqref{sets}, until a constant matrix at level $n+k$
is reached. Apply \eqref{poly} at that level. The triangle inequality
adds the costs in operator norm. Finally
$\eta_j\le2^{-j-5}\delta_n$ for $j>n$, giving the stated bound.
\end{proof}

\section{Cyclicity from two fixed scalar tests}
Fix $X\in\mathcal X$, a unit vector $f\in X(E)$ and a unit functional
$\Lambda\in X(E)^*$. All duality pairings are bilinear. We will find
a polynomial $q$ with $\Real\Lambda(q(T)f)>0$.

\subsection*{Scalar densities}
For each $e\in E$, the set function $B\mapsto\Lambda(\ind_B e)$ is a
countably additive scalar measure by order continuity, absolutely
continuous with respect to Lebesgue measure. Its total variation is at
most $\norm1_X\norm e$ by testing on simple functions of modulus one.
Let $g_e$ be its scalar Radon--Nikodym density. Then $e\mapsto g_e$
is linear into $L^1$ and
\begin{equation}\label{density}
 \Lambda(h e)=\int_\Omega h g_e,\qquad
 \int_\Omega |h g_e|\le \norm h_X\norm e\qquad(h\in X).
\end{equation}
The identity holds for bounded $h$ by uniform simple approximation,
and testing with a measurable phase gives the bound for such $h$.
Truncation, monotone convergence for the bound and order continuity
for the identity give \eqref{density} in full. In particular there is
no need to represent $\Lambda$ by a strongly measurable $E^*$-valued
function.

At level $n$ form the two coordinate vectors
\[
 v_{Ii}(s)=\phi_i^n(f(I(s))),\qquad
 u_{Ii}(s)=g_{e_i^n}(I(s)).
\]
Substituting into \eqref{defR} and changing variables gives
\begin{equation}\label{pair}
 \Lambda(\R_n(A)f)=\int_0^1[A(s)v(s),u(s)]_n\,ds.
\end{equation}
Every product $v_{Jj}(s)u_{Ii}(s)$ is integrable. Indeed, copy the
scalar function $\phi_j^n(f)$ from $J$ to $I$ as in Lemma~\ref{norm}
and apply the absolute estimate in \eqref{density} with $e=e_i^n$.

\subsection*{A large set of admissible pairs}
We claim that the measure of $\{s:(v(s),u(s))\in\D_n\}$ tends to one.
The integral of $\sum_{Ii}(|v_{Ii}(s)|+|u_{Ii}(s)|)$ is bounded by
\[
 \frac{\norm{f}_{L^1(\Omega;E)}\sum_i\norm{\phi_i^n}
              +\norm1_X\sum_i\norm{e_i^n}}{\min_{I\in\I_n}|I|}.
\]
Dividing by $M_n$ gives a quantity tending to zero, so the upper bounds
in the definition of $\D_n$ hold outside a set of vanishing measure.

Choose once and for all one earlier functional $\phi$ and one earlier
vector $e$ from the coordinate families such that
$h=\phi(f)$ and $l=g_e$ are both nonzero in $L^1$. The first choice
exists by countable separation. For the second, simple functions with
values in the union of the vector spans are dense in $X(E)$. Indeed,
strong measurability gives simple approximants converging almost
everywhere. Setting each approximant to zero where its norm exceeds
$2\norm{f(\cdot)}_E$ preserves convergence and gives a dominating
function, so order continuity gives norm convergence. Each of the
finitely many values can then be approximated in $E$. This proves
density for any input and hence the second choice by \eqref{density}.

For $w\in L^1$ and $\theta=0,1$ we have
\begin{equation}\label{average}
 \sum_{P\in\I_{n-1}} |P|\,
   \big|w\big(P((s+\theta)/2)\big)\big|
 \ \longrightarrow\ \norm w_1\qquad\text{in }L^1(ds).
\end{equation}
The mesh tends to zero since old intervals are bisected and the fresh
gap tends to zero in length. For $w$ continuous on $[0,1]$, the Riemann
sum error therefore tends uniformly to zero, including the uncovered
tail. For general $w$, the $L^1(ds)$ change on replacing $w$ by $w'$
is at most $2\norm{w-w'}_1$ by change of variables. Density proves
\eqref{average}.

Apply \eqref{average} to $h$ with $\theta=0$ and to $l$ with $\theta=1$.
Since the weights sum to at most one and both limits are positive, on a
set of measure tending to one some left half $I$ and some right half $J$
satisfy
$|h(I(s))|\ge1/n$ and $|l(J(s))|\ge1/n$.
Expressing $\phi$ and $e$ in the level-$n$ families now gives
$\max_{Ii\in L_n}|v_{Ii}|\ge1/(nc_n)$ and
$\max_{Ji\in H_n}|u_{Ji}|\ge1/(nc_n)$.
This proves the claim.

\subsection*{A single polynomial}
Fix $n$ so that the good set in the claim has measure at least $1/2$.
By compactness of $\D_n$, there is a finite list of matrices in $\A_n$
such that every pair in $\D_n$ satisfies
$\Real[Av,u]_n>\delta_n/2$ for some matrix on the list.
Select the first successful one on the good set and zero elsewhere.
This is a measurable matrix function. Its real pairing in \eqref{pair}
is at least $\delta_n/4$.

Approximate the finitely many selection sets in measure by finite unions
of dyadic intervals of a common depth, resolving overlaps in list order
and using zero on the remainder. The mismatch set is contained in the
union of the symmetric differences. By integrability of every entry
product in \eqref{pair}, the change in pairing can thus be made smaller
than $\delta_n/8$. Proposition~\ref{lift} applied to this dyadic function
supplies a polynomial $q$ with
\[
 \Real\Lambda(q(T)f)\ge\delta_n/8-\delta_n/32>0 .
\]
If the polynomial orbit of $f$ had proper closed span, Hahn--Banach
would give a unit functional annihilating it. This proves
Theorem~\ref{thm} over either field.\hfill$\square$

\section{Prescribing a high power in operator norm}\label{sec:cycle}

We now construct the second version on function spaces.
The exact identity below lets a single scaled high power approximate
any prescribed member of the polynomial algebra at a completed level.
The perturbation will use signs, even over the real field. Throughout
this part admissibility means strict lower triangularity with every
entry on the first subdiagonal \emph{nonzero}. The conclusions about
linear independence and the span of a tail used in Sections~\ref{sec:step}
and~\ref{sec:limit} need only this condition. The fibre transitions
remain nonnegative, so the ordering argument of Lemma~\ref{order} is
unchanged.

\begin{lemma}[A finite power identity]\label{finite}
Let $b$ be a strictly lower triangular matrix of size $d$, let $m\ge
\max(3,d)$ and let $p(0)=0$. For $c>0$ and $0<\tau<1$ there is an
operator $B$ on $m$ copies of $\F^d$, strictly lower triangular in
the order by original coordinate and then by copy, such that
\[
 B\longrightarrow b\oplus0\oplus\cdots\oplus0,\qquad
 B^m=c\tau^{m+d}\diag\big(p(b),p(b_\tau),\ldots,p(b_\tau)\big),
\]
where $b_\tau\to0$. The convergence is as $\tau\downarrow0$, with
$m,b,p$ fixed and $c$ bounded. The construction is over the original
scalar field.
\end{lemma}

\begin{proof}
Work over the commutative algebra $\F[b]$ and index copies from $0$ to
$m-1$. First omit the return from the last copy. Use the real
factorization of $z^m-b^m$ into $z-b$, also $z+b$ when $m$ is even,
and factors
\[
 z^2-2(\cos\theta)bz+b^2,\qquad
 \theta=2\pi j/m,\quad 1\le j<m/2.
\]
The scalar polynomial identity is valid over both fields after inserting
$b$. Represent the first linear factor by the diagonal block $b$ on
copy zero, the other linear factor if present by $-b$, and each
quadratic by the two-copy block
\[
 \begin{pmatrix}
  (\cos\theta)b & -(\sin^2\theta)b^2/\tau\\
  \tau I & (\cos\theta)b
 \end{pmatrix}.
\]
Put the blocks consecutively and connect each to the next by the
subdiagonal entry $\tau I$. Every first subdiagonal entry in the
copy matrix is now $\tau I$. Before adding the return, the characteristic
polynomial over $\F[b]$ is $z^m-b^m=z^m$ by block triangularity.
Insert the entry $c\tau^{d+1}p(b)$ in row zero and column $m-1$.
The only new determinant term is $-c\tau^{m+d}p(b)$, since deleting
that row and column leaves an upper triangular minor with diagonal
$-\tau I$. Cayley--Hamilton gives for this matrix $B_0$
\[
 B_0^m=c\tau^{m+d}\diag(p(b),\ldots,p(b)).
\]

Put $D_\tau=\diag(\tau,\tau^2,\ldots,\tau^d)$ and conjugate $B_0$ by
$\diag(I,D_\tau,\ldots,D_\tau)$, multiplying by this matrix on the
left and its inverse on the right. Denote the result by $B$ and set
$b_\tau=D_\tau bD_\tau^{-1}$. Since $b$ is strictly lower triangular,
$b_\tau=O(\tau)$ entrywise. On auxiliary copies the upper entries of
the quadratic blocks are now $O(\tau)$ as well, since
$b_\tau^2/\tau=O(\tau)$. Each connecting entry tends to zero, including
the entry $\tau D_\tau$ leaving the first copy. The return becomes
$c\tau^{d+1}p(b)D_\tau^{-1}=O(\tau)$. This proves the limit and the
claimed identity by similarity.

To check triangularity, every block involving $b$, $b^2$ or $p(b)$
strictly raises the original coordinate, even after multiplication by
diagonal matrices. The other entries raise the copy index at fixed
original coordinate. This also explains why the two-copy block for
a conjugate pair works over the reals without losing the triangular
order.
\end{proof}

\begin{lemma}[A prescribed power and independent halves]\label{both}
At any completed level as in Lemma~\ref{step} with the modified
admissibility condition, let $p(0)=0$, $p'(0)\ne0$. For any sufficiently
large prescribed $m$ one can obtain both conclusions of
Lemma~\ref{step} and, for some $\lambda>0$, make
\[
 \big|\lambda^{-1} S^m-p(x)\big|_{\max}
 \quad\text{arbitrarily small},\qquad x=D(t,t).
\]
The next partition is fixed once $m$ and the old data are fixed.
\end{lemma}
\begin{proof}
Let $b=\mathcal U t\mathcal V$ have size $d$ and take $m\ge\max(3,d)$.
Use $m$ copies of each half-family with a spacer interval between
the two groups. The original halves are the respective zeroth copies.
The $2(m-1)$ auxiliary families and the spacer divide the fresh gap
into equal intervals as before. Use Lemma~\ref{finite} separately on
the two groups with $c=1$ on the left and $c=1+\gamma$ on the right,
where $\gamma>0$. Write $H$ for their direct sum with zero on the spacer
and $\lambda=\tau^{m+d}$. For fixed $\gamma$, as $\tau\downarrow0$,
\[
 H\to x,\qquad \lambda^{-1}H^m\to
 D\big(p(t),(1+\gamma)p(t)\big).
\]
The order within each group is that of Lemma~\ref{finite}, with the
entire left group preceding the spacer and the right group following it.
Each original right coordinate thus comes after
all original left coordinates and the spacer.

There is a polynomial $r$ with $r(0)=0$ and $r(t)p(t)=t^2$.
Indeed $p(z)=z u(z)$ with $u(0)\ne0$ and $u$ is a unit modulo
$z^{d_n}$. Multiply its truncated inverse by $z$. Define
\[
 W_+(H)=\gamma^{-1} r(H)(\lambda^{-1}H^m-p(H)),\qquad
 W_-(H)=H^2-W_+(H).
\]
Both are polynomials without terms of degree below two and tend to
$D(0,t^2)$ and $D(t^2,0)$ respectively for fixed $\gamma$.
Consequently the same formula for $G$ as in Lemma~\ref{step} separates
all pairs in the compact set, uniformly.

First choose $\gamma$ small for the extra target $\lambda^{-1}H^m$
to be close in the limit to $p(x)$, then take $\tau$ small for all
three approximations. Finally add a sufficiently small positive multiple
of the forward shift to $H$ to obtain $S$. Avoid the finitely many
multipliers that would cancel a subdiagonal entry. With all other
parameters now fixed, continuity preserves the strict estimates,
including the estimate for the possibly large scalar $\lambda^{-1}$.
Use $W_\pm(S)$ in $G$. This proves the assertion.
\end{proof}

\section{Analytic recovery at critical points}\label{sec:hol}
A local analytic inverse suffices for $f'(0)\ne0$. When the critical
order is $r>1$, the approximation of a high power must instead be
coordinated with $r$. The next argument treats an uncountable family
of germs with one accuracy requirement at each stage.

\begin{lemma}\label{jets}
Let $x$ be a fixed nilpotent matrix with $x^d=0$ and fix $m$ divisible
by $r\ge1$. Fix $B\ge1$ and consider all
\[
 F(z)=z^r u(z),\qquad
 u(z)=1+\sum_{j\ge1}u_jz^j,\qquad |u_j|\le B^j .
\]
Suppose $S$ is a nilpotent matrix of the same size as $x$, $S\to x$
and $\lambda^{-1}S^m\to x$ with $\lambda>0$. For each $F$ there is a
polynomial $P_F$ of degree less than $d$ with zero constant term,
depending only on $u,m,r,d$, such that
\[
 P_F\big(\lambda^{-1} F(S)^{m/r}\big)\longrightarrow x
\]
uniformly over this family of germs. The coefficients of $P_F$ are
uniformly bounded for fixed $B,m,r,d$.
\end{lemma}
\begin{proof}
In $\F[z]/(z^d)$ the series $g(z)=z u(z)^{m/r}$ has a compositional
inverse $P_F$ with zero constant term. Indeed successively make each
coefficient of $P_F(g(z))$ agree with that of $z$. At each positive
degree the as yet unknown coefficient is multiplied by one.
The resulting coefficients are polynomials in finitely many bounded
coefficients of $u$. This proves the uniform bound. Evaluation of
$u(S)$ uses only terms below the fixed matrix size, so $u(S)-u(x)\to0$
uniformly. Hence
\[
 \lambda^{-1} F(S)^{m/r}=(\lambda^{-1}S^m)u(S)^{m/r}
       \longrightarrow x u(x)^{m/r}.
\]
The bounded coefficients and fixed degree permit applying $P_F$
uniformly. The result is $x$ by the truncated inverse identity.
\end{proof}

The lemma does not require $S^m/\lambda$ to be a polynomial of low
degree. The coefficients of the eventual approximating polynomial
in $F(S)$ may be very large. To pass it to a limit operator we need
one more uniform estimate.

\begin{lemma}\label{stability}
In any unital Banach algebra let $V$ be a nilpotent contraction,
$V^d=0$. For contractions $W$ close enough to $V$, the power series
$u(W)$ above converge in norm. Moreover
$\norm{u(W)-u(V)}\to0$ uniformly in $u$ and in the algebra with these
same $B,d$. The same holds for any fixed finite sequence of additions,
multiplications and evaluations of polynomials of bounded degree and
bounded coefficients in these values and the argument.
\end{lemma}
\begin{proof}
If $\norm{W-V}\le h$, then $\norm{W^d}\le dh$. For $j=qd+s$,
$0\le s<d$, we have $\norm{W^j}\le(dh)^q$. The sum of the norms of
the terms from degree $d$ on is at most
\[
 \left(\sum_{s=0}^{d-1}B^s\right)
 \frac{B^d dh}{1-B^d dh}
\]
whenever $B^d dh<1$. The earlier terms are controlled by telescoping.
Uniform boundedness and the product identity for differences prove
the remaining assertion.
\end{proof}

\section{A single operator for all targets and all germs}
\begin{proof}[Proof of Theorem~\ref{analytic}]
Repeat the construction of Sections~\ref{sec:coordinates}--\ref{sec:limit}
and the cyclicity proof, using Lemma~\ref{both} in place of
Lemma~\ref{step}. Start with a sufficiently small forward shift at the
initial level. All uses of subdiagonal positivity in the cyclicity and
compactness arguments were only uses of nonvanishing. The nonnegative
coordinate transitions still give the required ordering under fibre
refinement. We specify the additional requirements, including their
order of choice.

\smallskip\noindent\emph{Scaled powers.}
On alternate transitions from level $n$ to $n+1$, prescribe a pair
$(S_0,p)$ with $S_0\in\mathcal S$ and $p$ a polynomial over a countable
dense subfield of $\F$ with $p(0)=0$ and $p'(0)\ne0$.
Repeat each pair infinitely often. Choose $m\in S_0$ larger than the
previous exponents and large enough for Lemma~\ref{both}. Alongside
the old requirements, arrange
\[
 \norm{\lambda^{-1}T_{n+1}^m-p(T_n)}\le 2^{-n}
 \quad\text{in every }X(E).
\]
This follows from \eqref{bound}, \eqref{refinement} and the additional
target of Lemma~\ref{both}. After completing this stage, restrict the
next tolerance $b_{n+2}$ further to ensure that
$2b_{n+2}m/\lambda\le2^{-n}$. The geometric bound on later changes
then gives $\norm{\lambda^{-1}T^m-p(T_n)}\le2^{1-n}$.

Along the repetitions of a fixed request, $p(T_n)\to p(T)$ uniformly
by telescoping. The polynomials used are dense in coefficient norm on
each bounded-degree space of polynomials without constant term, allowing
an arbitrarily small nonzero linear coefficient when necessary.
Since $\norm T\le1$ throughout, we have the asserted uniform
approximation for every such polynomial. Taking the norm closure in
each space proves the first operator equality. The same proof permits
deleting any finite set of times.

\smallskip\noindent\emph{Critical orders and coefficient bounds.}
On the remaining transitions at level $n\ge1$ use $p(z)=z$ in
Lemma~\ref{both} and take $m$ sufficiently large and divisible by
$1,\ldots,n$. The new dimension and $C_{n+1}$ are now fixed.
Use Lemma~\ref{jets} with $x=D(t_n,t_n)$, $d=d_{n+1}$, $B=n$ and
each $1\le r\le n$. In the notation there, require
\begin{equation}\label{simultaneous}
 \norm{P_F(\lambda^{-1}F(T_{n+1})^{m/r})-T_n}\le 2^{-n}
\end{equation}
uniformly over all those families and spaces. Indeed we can make
both $S-x$ and $\lambda^{-1}S^m-x$ arbitrarily small by
Lemma~\ref{both}. The matrix error required in Lemma~\ref{jets} is
$2^{-n}/C_{n+1}$. Every function applied to the level matrix in the
composite expression has overall constant term zero, so it transfers
by multiplicativity and \eqref{bound}. When $u(0)=1$ one must apply
this reasoning to $F(z)=z^r u(z)$ as a whole.

After $\lambda$ and $T_{n+1}$ are fixed, apply Lemma~\ref{stability}
with $V=T_{n+1}$ and $d=d_{n+1}$. The factors $\lambda^{-1}$, the
exponents and the coefficient bounds on $P_F$ are now fixed finite
constants. By reducing the next tolerance $b_{n+2}$ we may replace
$T_{n+1}$ by $T$ on the left of \eqref{simultaneous} at additional
cost at most $2^{-n}$, uniformly over the same families and spaces.
These requirements affect only future perturbations. Neither
the margin $\delta_n$ nor any earlier constraint is changed.

A nonconstant germ $f$ has the form $f(0)+c F(z)$ with $c\ne0$ and
$F(z)=z^r u(z)$ as above. Its positive radius of convergence gives
$|u_j|\le B^j$ for some finite $B\ge1$ and all $j\ge1$. Every
sufficiently late transition of the second type includes this entire
family. Since $T_n\to T$ uniformly, \eqref{simultaneous} and its
perturbation bound give $T\in\mathcal B_0(f(T)-f(0)I)$ with the
stated uniformity. Conversely the series for $f(T)-f(0)I$ converges
in norm by quasinilpotence and has zero constant term.
This proves the other inclusion. Adding scalars back gives equality
of the unital closed algebras, hence of their commutants and invariant
subspaces.

Finally $T$ is injective, since its kernel is invariant and $T$ is
transitive on an infinite-dimensional space. Given $v\ne0$, the
polynomial orbit of $Tv$ is dense and consists of $p(T)v$ with $p(0)=0$.
The first assertion therefore makes $\{cT^m v:c>0,\ m\in S_0\}$ dense.
\end{proof}

\section{Examples and boundaries of the conclusions}
\paragraph{Mixed norms and a common sequence of powers.}
Take $E=\ell^q$ with $1\le q<\infty$. The positive construction acts
on every $L^p(\Omega;\ell^q)$, $1\le p<\infty$, with the same formula
as on $L^1(\Omega;\ell^q)$. At $p=q$ the norm reduces to a scalar
Lebesgue norm on a product. For $p\ne q$ it involves an inner sum of
$q$th powers and an outer integral of a different exponent.
The proof allows this change of the outer norm without changing the
fibre coordinates. It also applies, for example, to
$E=C([0,1]^2)$, where point evaluations supply the coordinate
functionals.

For a separate operator furnished by Theorem~\ref{analytic} take
$\mathcal S$ to contain all infinite arithmetic progressions, the
perfect squares and the set $\{2^{2^k}:k\ge1\}$. Even on the last
set, one sequence of exponents $m_j$ and positive numbers $c_j$
satisfies
\[
 c_jT^{m_j}\longrightarrow -T+3T^2
\]
in norm simultaneously on every $L^p(\Omega;E)$, $1\le p<\infty$.
This convergence holds for all input vectors at once. A prescribed
countable family cannot be replaced by the family of \emph{all}
infinite subsets. For a fixed nonzero vector, either its normalized
orbit fails to be dense in the sphere, or it visits one small open
ball of the sphere infinitely often. Restricting to those visits
precludes density in a disjoint open ball.

\paragraph{A critical germ.}
For $f(z)=z^2+z^3$ the local derivative vanishes. At an even exponent
$m$ the normalized expression is
$\lambda^{-1}T_{n+1}^m(I+T_{n+1})^{m/2}$.
The polynomial inverse used for the finite jet begins with
$z-(m/2)z^2$ when the nilpotent truncation keeps both terms.
Its coefficients can depend on $m$. The stability step occurs after
that choice. No bound on these coefficients uniform in $m$ is needed.

\paragraph{Closed cones and direct sums.}
A closed subset invariant under $T$ and multiplication by positive
scalars is either trivial or the whole space in Theorem~\ref{analytic},
by density from every nonzero vector. This conclusion about cones does
not exclude all closed invariant subsets. For example the closure of
a single orbit is countable with only zero as a possible accumulation
point, since $T^n\to0$. Also the diagonal in a direct square is always
an invariant subspace. In Corollary~\ref{direct} the stronger conclusion
that \emph{no vector} is cyclic for the direct square requires the
bilinear kernel argument.

\paragraph{Two different Banach algebras.}
In Theorem~\ref{analytic} the normed algebra $\mathcal B_0(T)$ is
supercyclic in Shkarin's sense. Its norm is an operator norm on a
closed subalgebra. This gives no identification of its underlying
Banach space with $X(E)$. By contrast, Theorem~\ref{chaos} specifies the
entire underlying Banach space in advance and constructs the product
in that very norm. The common device is control of a power chosen much
later than the finite object it is required to approximate.

\paragraph{Use of AI.}
An OpenAI language model developed the proof, drafted the manuscript
and carried out an adversarial rereading. The argument is a written
mathematical proof. No formal verification is claimed.

\end{document}